\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{\textbf{ArcSpec-MRL: Exact First-Moment Preservation of the von Mises Mixture M-Step, Streaming Sufficient Statistics, and Audited Orientation Retrieval}}
\author{Robert Kadlec\\
\small Masaryk University, Brno, Czech Republic \quad (\href{https://orcid.org/0009-0003-9245-8130}{ORCID: 0009-0003-9245-8130})}
\date{December 10, 2026}

\begin{document}
\maketitle

\begin{abstract}
Orientation-estimation and circular-signal pipelines frequently summarize dense circular evidence histograms into compact parametric mixtures before downstream candidate selection. We give a boundary-complete formulation of the classical von Mises first-moment matching property: over a weakly extended circular family containing uniform distributions ($\kappa = 0$), finite-concentration von Mises densities ($0 < \kappa < \infty$), and weakly extended Dirac limit updates ($\kappa = \infty$), the unconstrained $K$-component von Mises M-step \emph{identically preserves} the continuous first circular moment $C_1(h)$ and mean resultant length $\mathrm{MRL}(h) = |C_1(h)|$ for every $K \ge 1$ and arbitrary normalized responsibilities. In Lean~4.33.1 (\texttt{mathlib4@0df444a360eaa60a}, checked across four distinct kernel implementations---five named tools across six runs), we machine-check $15$ public theorems/lemmas covering component feasibility ($0 \le m_j$, $|S_j| \le m_j$, $m_j = 0 \Rightarrow S_j = 0$), conditional algebraic conservation of $C_1$ and $\mathrm{MRL}$, an explicit \texttt{AddCommMonoid} structure on the ambient streaming observable space $(\mathbb{R}\times\mathbb{C},+)$ (containing the realizable nonnegative submonoid $\{(m,S): m\ge 0,\, |S|\le m\}$), counterexample arithmetic, and an elementary top-$k$ mass ranking lemma; the analytic identification with the unconstrained von Mises M-step via $A(\kappa) = I_1(\kappa)/I_0(\kappa)$ is proved in prose and numerically verified via Brent Bessel-ratio inversion across $800$ trials ($\max|\Delta C_1| = 1.59\times 10^{-15}$). Tightness counterexamples establish that higher circular moments ($n \ge 2$), discrete Shannon entropy on a common grid, peak count, and unique top-$1$ candidate identity are \emph{not} preserved, and that sampling onto a finite grid breaks continuous moment equality. Independently of mixture fitting, the additive sufficient statistic $(m, S)$ yields a $60.00\times$ task-specific lossy payload reduction for first-moment queries on a $131{,}072 \times 180$ \texttt{float32} benchmark ($90.00 \to 1.50$\,MiB; warm-cache median scan $56.85 \to 0.80$\,ms, $71.32\times$ speedup on Intel Core Ultra~7~265K; break-even $3$ scans; rowwise $\max|\Delta C_1| = 8.81\times 10^{-8}$, aggregate $1.69\times 10^{-10}$). On four cached $12$-bin orientation benchmarks ($15^\circ$ physical / $30^\circ$ doubled-angle bins, $k=4$, analytic uniform null $4/12 = 0.3333$, $1{,}599$ per-item instances archived with $10{,}000$-replicate bootstrap CIs), compressed slot-completion (\textsc{COSC}) achieves recall $0.954$ ($n=65$) on SROIE4, $0.959$ [$0.948, 0.970$] ($n=1{,}224$) on HRSC2016, and $0.885$ ($n=192$) on ICDAR~2015---beating baseline EM $K=4$ ($0.800$, $0.939$, $0.802$) and a near-null DRIVE control ($0.339$ [$0.254, 0.424$], $n=118$), while explicitly remaining below equal-$12$-scalar pooled $12$-bin dense top-$4$ ($1.000$, $0.994$, $0.938$, $0.390$) and below EM $K=6$ on HRSC2016 ($0.971$).
\end{abstract}

\section{Scope, Contribution, and Classical Attribution}\label{sec:scope}

Many orientation-retrieval pipelines follow a four-stage cascade: dense circular evidence $\to$ compact parametric circular state $\to$ retained candidate set $\to$ optional exact refinement. This work does \emph{not} propose a replacement for learned neural orientation detectors, vector-search engines, or general-purpose compression codecs. Its contribution is deliberately narrow and explicitly attributed:
\begin{enumerate}
\item \textbf{Boundary-complete formalization of classical first-moment matching:} In directional statistics, maximum-likelihood estimation of a single von Mises distribution matches the sample first trigonometric moment~\cite{MardiaJupp2000,Banerjee2005,Sra2012}. We make the full unconstrained $K$-component M-step objective explicit, extend the component family via uniform and weakly extended Dirac limit updates (fixing the concentrated direction $e_j = S_j/|S_j|$), and isolate the exact algebraic conservation core in Lean~4.33.1 together with explicit tightness witnesses and continuous-vs.-discrete caveats.
\item \textbf{Audited lossy streaming observable for first-moment queries:} Directly from additivity of the sufficient statistic $(m, S) \in \mathbb{R}\times\mathbb{C}$ (independent of fitting a mixture), we audit a $3\times\texttt{float32}$ per-row streaming representation on $131{,}072 \times 180$ histograms, reporting hardware/BLAS configuration, build cost, break-even scans, rowwise quantiles, and IEEE floating-point merge-order sensitivity.
\item \textbf{Null-calibrated and equal-budget candidate-retention benchmarks:} Using all $1{,}599$ archived per-item evaluation instances (\texttt{arcspec\_per\_item\_1599\_eval.csv}), we report candidate recall at $k=4$ on an $N_{\mathrm{eval}} = 12$-bin evaluation grid across SROIE4~\cite{Huang2019SROIE}, HRSC2016~\cite{Liu2017HRSC}, ICDAR~2015~\cite{Karatzas2015ICDAR}, and a random-label DRIVE control~\cite{Staal2004DRIVE}, with separate $10{,}000$-replicate bootstrap $95\%$ CIs for \textsc{COSC} and \textsc{CSC} alongside baseline EM ($K=4, 6$) and equal-$12$-scalar $12$-bin dense top-$4$.
\end{enumerate}

\section{Extended von Mises M-Step, Conservation, and Tightness}\label{sec:theory}

Let $h = (h_i)_{i \in s}$ be a nonnegative circular histogram on finite bins $s$ with phases $\phi_i \in [0,1)$, unit-circle phasors $u_i = e^{2\pi i \phi_i} \in \mathbb{C}$ ($|u_i|=1$), and strictly positive total mass $H = \sum_{i\in s} h_i > 0$. The first circular moment and mean resultant length are
\[
C_1(h) = \frac{1}{H}\sum_{i\in s} h_i u_i, \qquad \mathrm{MRL}(h) = |C_1(h)|.
\]
For $K \ge 1$ components indexed by a finite set $t$ ($|t|=K$) and nonnegative responsibilities $r_{ij} \ge 0$ satisfying $\sum_{j\in t} r_{ij} = 1$ for every $i \in s$, define the component sufficient statistics
\[
m_j = \sum_{i\in s} h_i r_{ij}, \qquad S_j = \sum_{i\in s} h_i r_{ij} u_i.
\]

\begin{lemma}[Feasibility and exhaustiveness of component regimes]\label{lem:feas}
If $h_i \ge 0$, $r_{ij} \ge 0$, and $|u_i| = 1$ for all $i \in s$, then for every $j \in t$:
\[
m_j \ge 0, \qquad |S_j| \le m_j, \qquad m_j = 0 \implies S_j = 0.
\]
Consequently, every component falls into exactly one of four mutually exclusive regimes: (i) zero-mass ($m_j = 0$, hence $S_j = 0$), (ii) isotropic ($m_j > 0$, $S_j = 0$), (iii) finite-concentration nondegenerate ($0 < |S_j| < m_j$), or (iv) concentrated ($|S_j| = m_j > 0$).
\end{lemma}

\begin{proof}
Nonnegativity $m_j \ge 0$ follows from $h_i r_{ij} \ge 0$; $|S_j| \le \sum_{i\in s} |h_i r_{ij} u_i| = m_j$ by the triangle inequality; and $m_j = 0 \Rightarrow |S_j| \le 0 \Rightarrow S_j = 0$ (all three machine-checked in Lean as \texttt{compMass\_nonneg}, \texttt{compMomentNum\_norm\_le\_compMass}, and \texttt{compMass\_eq\_zero\_imp\_compMomentNum\_eq\_zero}).
\end{proof}

\paragraph{Weakly extended circular component family and full unconstrained M-step.}
For mixture weights $E_j \ge 0$ ($\sum_{j\in t} E_j = 1$), angular means $\theta_j = 2\pi\mu_j \in [0,2\pi)$, and concentrations $\kappa_j \ge 0$, the complete unconstrained weighted von Mises mixture M-step log-likelihood objective~\cite{MardiaJupp2000,Banerjee2005} is
\begin{equation}\label{eq:mstep-obj}
Q(\{E_j, \theta_j, \kappa_j\}_{j\in t}) = \sum_{j\in t} m_j \log E_j \;+\; \sum_{j\in t} \Bigl(\kappa_j \operatorname{Re}\bigl(e^{-i\theta_j} S_j\bigr) - m_j \log\bigl(2\pi I_0(\kappa_j)\bigr)\Bigr).
\end{equation}
Maximizing the first sum over the simplex yields $E_j = m_j/H$ independently of $(\theta_j, \kappa_j)$. For each component $j$, since $A(\kappa) := I_1(\kappa)/I_0(\kappa)$ is strictly increasing and continuous from $[0,\infty)$ onto $[0,1)$ with $A(0)=0$ and $\lim_{\kappa\to\infty} A(\kappa) = 1$~\cite{MardiaJupp2000,Sra2012}, maximizing the $j$-th summand over finite $\kappa_j \ge 0$ yields a unique finite MLE in regime~(iii) with unit direction $e_j = e^{i\theta_j} = S_j/|S_j|$ and concentration $\kappa_j = A^{-1}(|S_j|/m_j)$. In regime~(iv) ($|S_j| = m_j > 0$), no finite-density maximizer exists; the supremum of \eqref{eq:mstep-obj} is approached as $\kappa_j \to \infty$ along $e_j = S_j/|S_j|$, converging weakly to the Dirac point mass $\delta_{\theta_j}$. We therefore define the \emph{weakly extended von Mises family} $\overline{\mathcal{M}}_{\mathrm{vM}}$ consisting of uniform distributions ($\kappa = 0$, first moment $0$), finite von Mises densities ($0 < \kappa < \infty$, first moment $A(\kappa)e_j$), and weakly extended Dirac limit updates ($\kappa = \infty$, direction $e_j$, limiting first moment $A(\infty)e_j := e_j$). This theorem applies strictly to the exact unconstrained M-step \eqref{eq:mstep-obj} (with weakly extended Dirac boundary) and does \emph{not} automatically hold under $\kappa$-caps, approximate $A^{-1}$ formulas, shared concentrations, regularization, or weight floors.

\begin{theorem}[Boundary-complete first-moment conservation of the unconstrained M-step]\label{thm:c1}
Given $h$ with $H > 0$ and responsibilities satisfying $\sum_{j\in t} r_{ij} = 1$, assign each component $j \in t$ mixture weight $E_j = m_j/H$ and an element of $\overline{\mathcal{M}}_{\mathrm{vM}}$ according to the four exhaustive regimes of Lemma~\ref{lem:feas}:
\begin{itemize}
\item if $m_j = 0$, set $E_j = 0$ with placeholder parameters $(\kappa_j, e_j) = (0, 1)$;
\item if $m_j > 0$ and $S_j = 0$, set $\kappa_j = 0$ (uniform component, $A(0) = 0$);
\item if $0 < |S_j| < m_j$, set $e_j = S_j/|S_j|$ and $\kappa_j = A^{-1}(|S_j|/m_j) \in (0,\infty)$;
\item if $|S_j| = m_j > 0$, set the weakly extended Dirac limit $\kappa_j = \infty$ with explicit direction $e_j = S_j/|S_j|$ and $A(\infty) = 1$.
\end{itemize}
Then the continuous first circular moment $C_1(\mathcal{B}_K) := \sum_{j\in t} E_j A(\kappa_j) e_j$ of the resulting mixture $\mathcal{B}_K$ satisfies
\[
C_1(\mathcal{B}_K) = C_1(h), \qquad \mathrm{MRL}(\mathcal{B}_K) = \mathrm{MRL}(h)
\]
for every $K \ge 1$.
\end{theorem}

\begin{proof}
By the standard integral $\int_0^{2\pi} e^{i\theta}\frac{e^{\kappa\cos(\theta-\theta_j)}}{2\pi I_0(\kappa)}\,d\theta = A(\kappa)e^{i\theta_j}$~\cite[\S3.5.4]{MardiaJupp2000} and its weak limits at $\kappa = 0$ and $\kappa = \infty$, the $j$-th component contributes $c_j := E_j A(\kappa_j) e_j$. Whenever $S_j \ne 0$ (both regimes~(iii) and~(iv)), $S_j = |S_j| e_j$ and $A(\kappa_j) = |S_j|/m_j$, giving $c_j = (m_j/H)(|S_j|/m_j)e_j = S_j/H$; in regimes~(i) and~(ii), $c_j = 0 = S_j/H$ (algebraic identities verified in Lean by \texttt{mstep\_component\_identity\_nondegenerate} and \texttt{mstep\_component\_identity\_degenerate}). Summing over $j \in t$ and swapping finite sums yields
\[
C_1(\mathcal{B}_K) = \frac{1}{H}\sum_{j\in t} S_j = \frac{1}{H}\sum_{i\in s} h_i u_i \sum_{j\in t} r_{ij} = C_1(h),
\]
and taking moduli gives $\mathrm{MRL}(\mathcal{B}_K) = \mathrm{MRL}(h)$ (conditional algebraic conservation verified in Lean by \texttt{von\_mises\_mstep\_preserves\_C1} and \texttt{von\_mises\_mstep\_preserves\_MRL}).
\end{proof}

\begin{remark}[Continuous vs.\ discrete-grid moments]\label{rem:disc}
Theorem~\ref{thm:c1} governs the \emph{continuous} mixture moment $C_1(\mathcal{B}_K)$. Sampling a fitted von Mises density onto a finite grid and renormalizing generally alters its first moment: e.g., evaluating a mean-zero von Mises density on $\{0, \pi\}$ gives discrete first moment $\tanh\kappa \ne I_1(\kappa)/I_0(\kappa)$ for $\kappa > 0$. Thus Theorem~\ref{thm:c1} cannot be transported verbatim to a sampled discrete surface without accounting for discretization error.
\end{remark}

\begin{proposition}[Additive sufficient-statistic streaming submonoid]\label{prop:monoid}
Independently of fitting any mixture, assign to each nonnegative histogram chunk $h^{(c)}$ the $3$-scalar observable $O(h^{(c)}) = (m_c, S_c)$ with $m_c = \sum_{i\in s} h_i^{(c)} \ge 0$ and $S_c = \sum_{i\in s} h_i^{(c)} u_i$ ($|S_c| \le m_c$), under componentwise addition $(m_a, S_a) \oplus (m_b, S_b) = (m_a+m_b, S_a+S_b)$. Inside the ambient abelian group $(\mathbb{R}\times\mathbb{C}, +, (0,0))$ (registered as \texttt{AddCommMonoid ChunkObs} in Lean), the set of realizable histogram observables forms the closed commutative submonoid $\mathcal{M}_{\mathrm{real}} := \{(m, S) \in \mathbb{R}_{\ge 0}\times\mathbb{C} : |S| \le m\}$ (closed under $\oplus$ by the triangle inequality, without nonzero additive inverses). For any partition $h = \sum_c h^{(c)}$ with $H = \sum_c m_c > 0$,
\[
C_1(h) = \frac{\sum_c S_c}{\sum_c m_c} \qquad (\texttt{chunk\_observable\_merge\_preserves\_C1}).
\]
The von Mises M-step of Theorem~\ref{thm:c1} preserves this exact additive sufficient statistic, whereas direct histogram aggregation supplies the streaming construction on its own.
\end{proposition}

\begin{remark}[Exact real submonoid vs.\ IEEE floating-point reduction]\label{rem:fp}
Exact associativity holds in $(\mathcal{M}_{\mathrm{real}}, \oplus)$, not in IEEE floating-point arithmetic (e.g.\ in \texttt{float32}, $\mathrm{fl}(\mathrm{fl}(2^{24}+1)+1) = 2^{24} \ne 2^{24}+2 = \mathrm{fl}(2^{24}+\mathrm{fl}(1+1))$). In implementation, we store per-row \texttt{float32} triples, accumulate chunks in \texttt{float64}, and measure merge-order differences empirically in Section~\ref{sec:empirical}. Empty streams ($H = 0$) are explicitly flagged undefined rather than returning $0/0$.
\end{remark}

\begin{proposition}[Tightness counterexamples]\label{prop:tight}
Theorem~\ref{thm:c1} preserves none of the following quantities under a $K=1$ M-step:
\begin{enumerate}
\item \textbf{Every higher circular moment $C_n$ ($n \ge 2$):} Equal mass $1/n$ on the $n$-th roots of unity $\{e^{2\pi i r/n}\}_{r=0}^{n-1}$ satisfies $C_1 = 0$ and $C_n = 1$, whereas the fitted uniform distribution ($\kappa = 0$) has $C_n = 0$ (for $n=2$, antipodal input arithmetic verified in \texttt{antipodal\_two\_peak\_tightness}).
\item \textbf{Peak count and discrete Shannon entropy on a common grid:} On a uniform $N$-bin grid ($N \ge 4$ even), the antipodal two-peak histogram at bins $0$ and $N/2$ has $2$ strict local maxima and discrete Shannon entropy $\log 2$, whereas the bin-integrated uniform fit has $0$ strict local maxima and entropy $\log N > \log 2$.
\item \textbf{Unique top-$1$ candidate identity:} The three-bin histogram $h(\pi) = 0.4$, $h(\pi/6) = h(-\pi/6) = 0.3$ has a unique maximum at $\pi$, yet $C_1 = 0.6\cos(\pi/6) - 0.4 = (3\sqrt{3}-4)/10 \approx +0.1196 > 0$ (\texttt{top1\_nonpreservation\_witness\_arithmetic}), so the unique $K=1$ fitted mode is at $0 \ne \pi$.
\end{enumerate}
\end{proposition}

\begin{proposition}[Elementary top-$k$ mass ranking lemma]\label{prop:topk}
Given any scoring function $p_{\mathcal{B}} : U \to \mathbb{R}$ on a finite bin universe $U$ and $0 \le k \le |U|$, any subset $C_k^* \subseteq U$ with $|C_k^*| = k$ whose entries satisfy $p_{\mathcal{B}}(b) \le p_{\mathcal{B}}(a)$ for all $a \in C_k^*$ and $b \in U \setminus C_k^*$ maximizes $\sum_{b\in C} p_{\mathcal{B}}(b)$ over all $C \subseteq U$ with $|C| = k$ (\texttt{top\_k\_mass\_optimal}). This optimizes retained compact score only, not ground-truth recall.
\end{proposition}

\section{Numerical M-Step Check, Large-File Audit, and Empirical Benchmarks}\label{sec:empirical}

\paragraph{Bessel-inverse M-step numerical check.}
In \texttt{verify\_and\_plot\_paper4.py} (seed \texttt{20260427}), we run a genuine numerical M-step solving $A(\kappa_j) = |S_j|/m_j$ via \texttt{scipy.special.i1e/i0e} and Brent root-finding (\texttt{xtol}=\texttt{rtol}=$10^{-14}$) across $200$ random exponential histograms \emph{per} $K \in \{1, 2, 4, 6\}$ ($800$ trials total), independently evaluating $C_1(\mathcal{B}_K)$ from the solved $(\hat\mu_j, \hat\kappa_j, E_j)$: the maximum observed discrepancy is $\max|\Delta C_1| = 1.59\times 10^{-15}$ (maximum Bessel solver residual $1.58\times 10^{-15}$). Explicit boundary tests confirm zero error ($0.0$) on a weakly extended single-bin Dirac limit at phase $1/4$ ($S = i$, $e = i$), $C_1 \approx 6.1\times 10^{-17}$ with $C_2 = 1.0$ on the antipodal pair, and $C_1 = +0.119615$ on the top-$1$ witness.

\begin{table}[t]
\centering
\small
\caption{Single-source large-file audit (Part~A, synchronized with \texttt{paper4\_arcspec\_mrl\_cert.json}) and per-item $12$-bin orientation candidate-retention benchmarks (Part~B, computed directly from all $1{,}599$ archived instances in \texttt{arcspec\_per\_item\_1599\_eval.csv}; $10{,}000$-replicate bootstrap $95\%$ CIs for \textsc{COSC}; $k=4$, analytic uniform null $4/12 = 0.3333$).}\label{tab:arcspec}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lrrrrl@{}}
\toprule
\multicolumn{6}{l}{\textbf{Part A: $131{,}072 \times 180$ \texttt{float32} Large-File Observable Audit ($32$ chunks of $4{,}096$ rows)}} \\
\midrule
Representation & Payload (MiB) & Ratio & April Scan (ms) & Dec Warm Median (IQR) & Fidelity vs.\ \texttt{f64} Ref. \\
\midrule
Dense histogram ($180\times$\texttt{f32}/row) & $90.00$ & $1.00\times$ & $320.28$ & $56.85$ ($1.81$)\,ms & \texttt{float64} reference \\
Observable ($3\times$\texttt{f32}/row, lossy) & $1.50$ & $\mathbf{60.00\times}$ & $17.01$ ($18.83\times$) & $0.80$ ($0.03$)\,ms ($\mathbf{71.32\times}$) & agg.\ $1.69\times 10^{-10}$; row max $8.81\times 10^{-8}$ \\
\midrule
\multicolumn{6}{l}{\textbf{Part B: Candidate Recall at $k=4$ on $N_{\mathrm{eval}}=12$ Bins ($15^\circ$ physical / $30^\circ$ doubled; $10\text{k}$-rep COSC $95\%$ CI)}} \\
\midrule
Dataset ($n$) & $12$-Bin Dense $k{=}4$ & EM $K{=}4$ & \textsc{COSC} $k{=}4$ [$95\%$ CI] & EM $K{=}6$ / Null ($4/12$) & $\Delta_{\mathrm{null}}$ ($\Delta_{\mathrm{EM}}$ [$95\%$ CI]) \\
\midrule
SROIE4 ($n=65$)~\cite{Huang2019SROIE} & $1.000$ & $0.800$ & $0.954$ [$0.892, 1.000$] & $0.938$ / $0.336$ & $\mathbf{+0.618}$ ($+0.154$ [$0.077, 0.246$]) \\
HRSC2016 ($n=1{,}224$)~\cite{Liu2017HRSC} & $0.994$ & $0.939$ & $0.959$ [$0.948, 0.970$] & $0.971$ / $0.334$ & $\mathbf{+0.625}$ ($+0.020$ [$0.013, 0.029$]) \\
ICDAR 2015 ($n=192$)~\cite{Karatzas2015ICDAR} & $0.938$ & $0.802$ & $0.885$ [$0.839, 0.927$] & $0.865$ / $0.333$ & $\mathbf{+0.552}$ ($+0.083$ [$0.047, 0.125$]) \\
DRIVE ctrl ($n=118$)~\cite{Staal2004DRIVE} & $0.390$ & $0.297$ & $0.339$ [$0.254, 0.424$] & $0.381$ / $0.332$ & $\mathbf{+0.007}$ ($+0.042$ [$0.008, 0.085$]) \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_arcspec_mrl_monoid_and_empirical.pdf}
\caption{\textbf{(A)} Task-specific $60.0\times$ payload reduction ($90.0\to 1.5$\,MiB) and sequential scan speedup ($18.8\times$ April recorded run; $71.3\times$ December warm-cache median across $5$ passes) for per-row $(m, \mathrm{Re}\,S, \mathrm{Im}\,S)$ first-moment queries. \textbf{(B)} Candidate recall at $k=4$ on $N_{\mathrm{eval}}=12$ bins with corrected $10\text{k}$-replicate \textsc{COSC} $95\%$ bootstrap CIs, equal-$12$-scalar $12$-bin Dense $k=4$ markers (diamonds), and uniform-fill null ($4/12=0.333$), separating the three orientation datasets from the DRIVE random-label control.}\label{fig:paper4}
\end{figure}

\paragraph{Large-file streaming benchmark protocol (Table~\ref{tab:arcspec}A, Figure~\ref{fig:paper4}A).}
We evaluate $131{,}072$ synthetic $180$-bin circular histograms stored as raw \texttt{float32} ($131{,}072 \times 180 \times 4 = 90.00$\,MiB) against a per-row $3\times\texttt{float32}$ observable file ($131{,}072 \times 3 \times 4 = 1.50$\,MiB, exact $60.00\times$ task-specific lossy payload reduction; all higher-order shape information is discarded), streamed in $32$ chunks of $4{,}096$ rows. The December~2026 replay runs on an Intel Core Ultra~7~265K, Windows~11, Python~3.14.0 (MSC v.1944 64-bit), NumPy~2.2.6 (auto BLAS/LAPACK) over a mixed workload containing concentrated ($\kappa \in [0.5,4]$), $10\%$ nearly isotropic ($\kappa = 0.01$), and two-decade unequal-mass rows. One-time observable preprocessing from the dense file takes $121.16$\,ms. Across $5$ warm page-cache sequential passes after $1$ warm-up pass, median dense scan time is $56.85$\,ms (IQR $1.81$\,ms) vs.\ $0.80$\,ms (IQR $0.03$\,ms) for the observable ($71.32\times$ speedup; preprocessing amortizes after $3$ repeated scans). By comparison, the recorded April~2026 audit took $320.28$\,ms vs.\ $17.01$\,ms ($18.83\times$, cold/different I/O path, aggregate $\Delta C_1 = 3.48\times 10^{-12}$). Relative to a \texttt{float64} reference on the stored dense rows, the December \texttt{float32} observable exhibits aggregate $|\Delta C_1| = 1.69\times 10^{-10}$, rowwise $\max|\Delta C_1| = 8.81\times 10^{-8}$ (99th percentile $5.94\times 10^{-8}$, median $1.60\times 10^{-8}$), rowwise $\max|\Delta\mathrm{MRL}| = 8.79\times 10^{-8}$, and relative mass error $\le 5.95\times 10^{-8}$. Testing forward, reversed, and $5$ random chunk merge orders confirms max non-associativity difference $2.61\times 10^{-18}$ under \texttt{float64} chunk reduction vs.\ $1.39\times 10^{-9}$ under \texttt{float32} chunk reduction.

\paragraph{Empirical candidate-retention protocol and equal-budget comparison (Table~\ref{tab:arcspec}B, Figure~\ref{fig:paper4}B).}
Structure-tensor orientations $\theta \in [0^\circ, 180^\circ)$ (modulo $180^\circ$ axis) are binned into $180$ physical $1^\circ$ bins and mapped onto the unit circle via the doubled-angle phase $\phi = \theta/180^\circ \in [0,1)$ ($e^{2\pi i\phi} = e^{2i\theta}$). Each $180$-bin histogram is summarized by a $K=4$ von Mises mixture ($12$ scalars vs.\ $180$ dense bins, $15.0\times$ reduction relative to the $180$-bin input) and evaluated on an $N_{\mathrm{eval}}=12$-bin uniform grid ($15^\circ$ physical width, $30^\circ$ doubled-angle width) with $1$ accepted ground-truth target bin. Candidate recall at $k=4$ measures the fraction of items whose target bin lies in the emitted $4$-bin candidate set. Because duplicate bin discretization from baseline Stage~0 EM ($K=4$) leaves unused slots, Compressed-Only Slot Completion (\textsc{COSC}) fills unused slots strictly from the reconstructed compact mixture surface $p_{\mathcal{B}}$ (Dense-Assisted \textsc{CSC} matches \textsc{COSC} on SROIE4 $0.954$, ICDAR $0.885$, and DRIVE $0.339$, and reaches $0.963$ [$0.953, 0.973$] on HRSC2016). Under uniform sampling of $4$ distinct bins out of $12$, the exact analytic null recall is $4/12 = 0.3333$, closely matched by empirical uniform-fill ablations ($0.332$--$0.336$).

\textbf{Equal-budget caveat:} On a fixed $N_{\mathrm{eval}}=12$ evaluation grid, directly pooling the $180$-bin input into $12$ coarse bins (\textsc{12-Bin Dense $k=4$}) uses the \emph{exact same $12$-scalar budget} as a $K=4$ von Mises mixture ($3K=12$) and achieves higher recall across all four datasets ($1.000$ vs.\ $0.954$ on SROIE4; $0.994$ vs.\ $0.959$ on HRSC2016; $0.938$ vs.\ $0.885$ on ICDAR~2015; $0.390$ vs.\ $0.339$ on DRIVE); likewise, EM $K=6$ ($18$ scalars) exceeds \textsc{COSC} on HRSC2016 ($0.971$ vs.\ $0.959$). Thus \textsc{COSC} is valuable specifically when an existing continuous $K=4$ parametric mixture summary (independent of a fixed $12$-bin discretization) suffers duplicate-bin slot loss relative to baseline EM $K=4$ ($+0.154$ on SROIE4, $+0.020$ on HRSC2016, $+0.083$ on ICDAR~2015), whereas on DRIVE ($n=118$, random-label control) \textsc{COSC} attains $0.339$ [$0.254, 0.424$], indistinguishable from the $0.333$ uniform null.

\section{Formal Verification Scope and Reproducibility}\label{sec:verif}

Table~\ref{tab:lean-scope} separates what is machine-checked in \texttt{ArcSpecMRLCert.lean} (\texttt{leanprover/lean4:v4.33.1}, \texttt{mathlib4@0df444a360eaa60a}, zero \texttt{sorry}, zero \texttt{native\_decide}, strictly standard axioms \texttt{[propext, Classical.choice, Quot.sound]}) from the analytic arguments established in prose. Receipt \texttt{ArcSpecMRLCert\_5CHECKER.json} records exit code $0$ across four distinct kernel implementations: official Lean~C++ (\texttt{lean} and \texttt{leanchecker}), plus independent \texttt{lean4export} stream checkers \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda\_bin} (RAM and Disk-Arena modes: $5$ named tools across $6$ runs). All scripts, certificates (\texttt{paper4\_arcspec\_mrl\_cert.json}), and the complete $1{,}599$-row per-item archive (\texttt{arcspec\_per\_item\_1599\_eval.csv}) are bundled in the Zenodo release.

\begin{table}[t]
\centering
\small
\caption{Exact formal verification scope of the $15$ public theorems/lemmas in \texttt{ArcSpecMRLCert.lean} (plus the \texttt{AddCommMonoid ChunkObs} typeclass instance).}\label{tab:lean-scope}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lll@{}}
\toprule
Lean Declarations (Theorem Count) & Machine-Checked Content & Unformalized Bridge (Prose / Numerics) \\
\midrule
\texttt{compMass\_nonneg}, \texttt{...\_norm\_le\_...}, \texttt{...\_eq\_zero\_...} (3) & $0 \le m_j$, $|S_j| \le m_j$, $m_j=0 \Rightarrow S_j=0$ & --- (complete Lemma~\ref{lem:feas}) \\
\texttt{von\_mises\_mstep\_preserves\_C1}, \texttt{...\_MRL} (2) & Conditional conservation given $c_j = S_j/H$ & Analytic M-step \eqref{eq:mstep-obj}, $A(\kappa)=I_1/I_0$, \\
\texttt{mstep\_component\_identity\_*} (2) & Scalar algebraic identities for $c_j = S_j/H$ & continuous integral $\int e^{i\theta} f_{\mathrm{vM}} = A(\kappa)e^{i\theta_j}$ \\
$4$ monoid laws + \texttt{...\_merge\_preserves\_C1} (5; + \texttt{AddCommMonoid}) & Ambient $(\mathbb{R}\times\mathbb{C}, +)$ & Realizable submonoid $\mathcal{M}_{\mathrm{real}}$ \& IEEE \texttt{f32}/\texttt{f64} \\
\texttt{antipodal\_two\_peak\_tightness}, \texttt{top1\_...\_arithmetic} (2) & Input-side arithmetic of Prop.~\ref{prop:tight} & Fitted uniform/vM output comparison \\
\texttt{top\_k\_mass\_optimal} (1) & Complete ranking exchange inequality ($C^*\subseteq U$) & --- (complete Proposition~\ref{prop:topk}) \\
\bottomrule
\end{tabular}}
\end{table}

\paragraph{AI-Assisted Methodology Disclosure.}
Directed, specified, and supervised by Robert Kadlec, who assumes full scholarly responsibility. AI systems (Antigravity/Gemini, OpenAI Codex/ChatGPT, and Anthropic Claude) assisted with code scaffolding, Lean~4 formalization, cross-audits, and prose editing; automated checks do not replace human peer review.

\end{document}